\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={A scaling window at fixed mean reliability for concatenated binary coset codes},pdfauthor={Yan Ru Pei},pdfkeywords={binary memoryless symmetric channels, concatenated codes, polar codes, erasure channels, scaling limits}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries A scaling window at fixed mean reliability\\for concatenated binary coset codes}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25110261}\end{center}
\begin{abstract}
We study repeated use of a one-bit binary linear coset encoder with full posterior decoding.
Suppose the probability $F(t)$ of recovery from independently revealed coordinates has
smallest positive fixed point $b\in(0,1)$ with $\lambda=F'(b)>1$.
We hold the mean absolute posterior bias at $b$ and vary its mean distance $h$ from
$\{0,1\}$. Among binary memoryless symmetric channels with these moments, one
three-point law maximizes the output mean at every depth. For $h=s\lambda^{-k}$ its
depth-$k$ output law converges in total variation to an analytic profile. The limiting
mean decreases from $b$ to zero, with strictly negative derivative for $s>0$.
For each fixed target $0<a<b$, the least $h$ guaranteeing an output mean at most
$a$ by depth $k$ is $s_a\lambda^{-k}+O_a(\lambda^{-2k})$, where the limiting mean at
$s_a$ is $a$. The key observation is that a pivotal child transmits its entire reliability law.
\end{abstract}

\section{Introduction}
A channel that reveals a bit half the time and erases it otherwise has the same
optimal error probability as a binary symmetric channel with crossover probability
$1/4$. A decoder that combines several observations can distinguish these two
kinds of uncertainty. For the concatenated Steane code, the half-erasure channel
is fixed by the decoding recursion. Every other symmetric channel with the same
error probability has logical error tending to $1/2$ \cite{pei}.
How many levels of concatenation does this take?

We ask the question for a binary linear encoder that represents a fair bit by a
uniform word in one of two cosets. Each coordinate is encoded again in the same
way, with fresh independent randomness. At the leaves we use independent copies
of a binary memoryless symmetric channel. The decoder keeps the full posterior
distribution of each bit. Its reliability $R$ is the absolute difference of the two
posterior probabilities, so the optimal error probability is $(1-\E R)/2$.
An erasure experiment has $R$ equal to zero or one. We measure the departure
from that situation by $h=\E\min(R,1-R)$.

Let $F(t)$ be the probability of determining the bit when each coordinate of
one block is revealed independently with probability $t$. Suppose the smallest
positive fixed point $b$ lies strictly between zero and one and has slope
$\lambda=F'(b)>1$. We fix $\E R=b$ throughout the input family.
At any given $h$, masses $1-b-h,2h,b-h$ at $0,1/2,1$ maximize the output
mean at every depth. For a fixed target mean $a\in(0,b)$ the longest time
to reach it is
$\log(1/h)/\log\lambda+O(1)$ as $h$ tends to zero. More precisely, we identify
the limiting distribution of the output reliability for the slowest input at
$h=s\lambda^{-k}$ and depth $k$. If this limiting law has mean $a$ at $s_a$,
the least softness guaranteeing output mean at most $a$ by depth $k$ is
asymptotic to $s_a\lambda^{-k}$. For the Steane block, $\lambda=63/32$.

The mean alone gives a misleading first estimate. The slowest input loses only
order $h^2$ in mean after one step. Tracking this loss by the scalar erasure
recursion would give twice the leading logarithmic time as an upper bound.
The full distribution moves at first order. If the bit is undecided but
revealing one additional coordinate would decide it, a noisy observation of
that coordinate passes its reliability unchanged to the decoder. The derivative
of the recursion at the erasure law is therefore $\lambda I$ on perturbations
of total mass zero. We use it to construct the scaling limit and then use the
same pivotal events to control the inverse of the limiting mean.

\paragraph{Related work.}
The encoder gives a repeated bit-channel of a binary kernel in the sense of
Korada, \c{S}a\c{s}o\u{g}lu and Urbanke \cite{korada}. Extend the row for the
input bit and a basis of the randomizing subspace to a basis by prepending
rows. Conditioning on the preceding bits removes a known translation.
We follow the same bit-channel at every level. Geiger \cite[Example~4]{geiger}
studies periodic paths for erasure inputs. Exact decoding on concatenation trees
and effective channel maps also appear in \cite{poulin,rahn}.
The three-point comparison below uses the channel upgrading principle of
Tal and Vardy \cite[Lemma~11]{tal}.

For iterated majority, Ahlberg and Steif \cite[Section~3]{ahlberg} construct a
scalar scaling limit by perturbing the input probability at a repelling fixed
point. Here the input mean is fixed, and the first change of the limiting mean
is quadratic. Our iteration acts on measures. Its large-argument tail admits
a periodic amplitude, as in scalar hierarchical iterations \cite{costin}.
We give proofs for this channel map. The conclusions concern perturbations of
the erasure law and leave the location of a threshold along the binary symmetric
channel family open.

\section{The channel and the window}\label{sec:window}
Fix a subspace $C\subseteq\F^n$ and $v\in\F^n\setminus C$.
For the uniform input bit $U$, draw $X$ uniformly from $C+Uv$. A canonical
binary memoryless symmetric (BMS) channel with law $\mu$ first samples
$r\in[0,1]$ independently of the transmitted bit. It reports $r$ and a copy
of that bit flipped with probability $(1-r)/2$. This represents a general
BMS observation by its absolute posterior bias and the more likely bit, with
a fair tie break. Indeed, under a uniform prior, symmetry pairs the two signs
at each bias, and Bayes' rule gives the stated flip probability. The posterior
is a sufficient statistic for the bit.

Send each coordinate through an independent copy of this channel.
Write $\Phi(\mu)$ for the law of the absolute posterior bias of $U$ given
all observations. Translation of the reported bits by $v$ exchanges the two
input distributions. Thus the output is again a BMS experiment, and independent
encoding below each child gives $\Phi^k$ at depth $k$. Put
\[
 t(\mu)=\int r\,d\mu(r),\qquad h(\mu)=\int\min(r,1-r)\,d\mu(r).
\]
We call $h$ the softness. For $E_t=(1-t)\delta_0+t\delta_1$, define
$f(S)$ to be one if knowing $X$ on $S\subseteq[n]$ determines $U$, and zero
otherwise. The two projected cosets are identical or disjoint, with a uniform
law on each image. Therefore
\[
 \Phi(E_t)=E_{F(t)},\qquad F(t)=\E_t f(S),
\]
where $\Prob_t$ includes each coordinate independently with probability $t$.

Assume throughout that the smallest positive fixed point $b$ of $F$ is
interior and $\lambda=F'(b)>1$. Then $F(t)<t$ for $0<t<b$, first near $b$
by the slope and then on the whole interval by continuity. Define
\[
 H=\min(b,1-b),\qquad
 T_h=(1-b-h)\delta_0+2h\delta_{1/2}+(b-h)\delta_1,\quad 0\le h\le H.
\]
For $i<j$, draw $S$ on the remaining $n-2$ coordinates at density $b$.
Let $A_{ij}$ be the probability that $f(S)=0$ and
$f(S\cup\{i\})=f(S\cup\{j\})=1$. Put $A=\sum_{i<j}A_{ij}$.
Let $d$ be the minimum size of a determining set.

\begin{theorem}\label{thm:main}
At mean $b$ and softness $h$, $T_h$ maximizes $t(\Phi^k\mu)$ simultaneously
for all $k\ge0$. As $k\to\infty$ the probability laws
\[
 P_k(s)=\Phi^k(T_{s\lambda^{-k}}),\qquad 0\le s\le H\lambda^k,
\]
converge in total variation to $P(s)$, with error $O_R(\lambda^{-k})$
on every $[0,R]$. The profile extends to an entire function of a complex
variable with values in the finite complex measures. It satisfies
\[
 P(0)=E_b,\qquad P'(0)=2\delta_{1/2}-\delta_0-\delta_1,\qquad
 P(\lambda s)=\Phi(P(s)).
\]
Its mean $m(s)=t(P(s))$ has $m'(s)<0$ for $s>0$, tends to zero at infinity,
and satisfies
\[
 m(s)=b-\frac{A}{\lambda^2-\lambda}s^2+O(s^3),\qquad A>0.
\]
\end{theorem}

For $0<a<b$ let $\tau_a(\mu)=\inf\{k\ge0:t(\Phi^k\mu)\le a\}$,
taking the empty infimum to be infinity. Write $h_k(a)$ for the smallest
$h\in[0,H]$ for which every input of mean $b$ and softness $h$ satisfies
$\tau_a\le k$, when such an $h$ exists.

\begin{corollary}\label{cor:cutoff}
For all sufficiently large $k$ the cutoff exists. With $s_a=m^{-1}(a)$,
\[
 h_k(a)=s_a\lambda^{-k}+O_a(\lambda^{-2k}),\qquad
 \sup_{\substack{t(\mu)=b\\h(\mu)=h}}\tau_a(\mu)
 =\tau_a(T_h)=\frac{\log(1/h)}{\log\lambda}+O_a(1)
 \quad(h\downarrow0).
\]
Every non-erasure input of mean $b$ has logical error tending to $1/2$.
Constants may depend on the encoder.
\end{corollary}

\section{One and two uncertain coordinates}\label{sec:pivotal}
An experiment is more informative than another if the latter can be simulated
from the former without the input. This order is preserved by independent
application to the coordinates after encoding. It orders the means because a
decoder can perform the simulation before deciding the bit.

\begin{lemma}\label{lem:upgrade}
Among channels of mean $b$ and softness $h$, $T_h$ is most informative.
These extremizers decrease in informativeness with $h$. For every $\mu$,
$t(\Phi\mu)\le F(t(\mu))$.
\end{lemma}
\begin{proof}
Given $r$, split it randomly between the adjacent grid points in
$\{0,1/2,1\}$ so the new reliability $r'$ has conditional mean $r$.
To recover the initial channel from the split one, sample $r$ given $r'$
using the joint law of the split and retain the reported bit. Conditional on
$r$, the resulting flip probability is $(1-r)/2$. The split preserves both
moments since their integrands are affine between knots. They specify the
three masses uniquely, giving $T_h$. Splitting a portion of the middle
mass evenly between the endpoints reduces $h$ to any desired smaller value.
Splitting directly on $\{0,1\}$ gives the erasure upper bound.
\end{proof}

Now keep all sites except $i$ at $E_b$. If their known set $S$ already
determines the bit, the remaining observation cannot help. If even
$S\cup\{i\}$ fails, the joint projection has the same law for both bits.
In the remaining case $i$ is pivotal. Conditional on the known values,
the two fibers on coordinate $i$ are nonempty disjoint subsets of a binary
alphabet, hence opposite singletons. The known values leave the prior uniform.
The observation at $i$ therefore gives its original reliability after a known
sign correction. If $\pi_i$ denotes the pivotal probability, replacing
$E_b$ at $i$ by $\mu$ changes the output law by exactly
$\pi_i(\mu-E_b)$. Differentiating the multiaffine reveal probability on
the diagonal gives $\sum_i\pi_i=\lambda$.

\begin{lemma}\label{lem:or}
The one-step mean satisfies $t(\Phi T_h)=b-Ah^2+O(h^3)$, and $A>0$.
\end{lemma}
\begin{proof}
Compare the channel with the one obtained by splitting all midpoint labels
evenly to the endpoints. The latter is $E_b$ at each site. Zero or one
midpoint gives no difference in the conditional mean by the pivotal argument.
Suppose that exactly $i,j$ have midpoint labels. Fix the other known sites
and their values. The decision rule for revealing these two sites is a monotone
Boolean function. A constant rule gives no difference. If the rule is a
single coordinate, that coordinate is fixed by the bit and the known values,
and the other has the same distribution for either bit. It is ancillary.

For the AND rule, both single-site marginals agree between the inputs and the
joint supports are disjoint affine translates. They must be the two parity
classes, each with its uniform law. The noisy parity has reliability $1/4$,
equal to the split mean. For the OR rule, each site is a known copy of the
bit up to sign. The two independent noisy copies agree with probability
$5/8$ and then have posterior bias $4/5$. Disagreement gives bias zero.
Their mean is $1/2$, against $3/4$ after splitting.

The specified midpoint pair occurs with probability $(2h)^2(1-2h)^{n-2}$.
The remaining sites are revealed with probability $(b-h)/(1-2h)=b+O(h)$
as $h\downarrow0$. Since the OR probability is polynomial in this parameter
and three or more midpoints have probability $O(h^3)$, the coefficient is $A$.

If every maximal failing set missed only one site, success would mean containing
all the sites omitted by these sets. Then $F$ would be a monomial, incompatible
with the fixed point and slope. Some maximal failing set therefore misses at
least two sites, giving a positive OR probability.
\end{proof}

\section{The limiting distribution}\label{sec:limit}
\subsection{An iteration on measures}
Work with finite complex Borel measures on $[0,1]$ in the total variation
norm $\norm{\nu}=|\nu|([0,1])$. The output rule at a fixed tuple
$r=(r_1,\ldots,r_n)$ is a probability kernel. Indeed, let $q_u(y,r)$ be
the probability of the reported word $y$ given $U=u$ and $r$. For each $y$
put mass $(q_0+q_1)/2$ at $|q_0-q_1|/(q_0+q_1)$, omitting zero weights.
These are Borel formulas. Integrating the kernel on each Borel set against
a product of complex measures gives a multilinear operator bounded in norm
by the product of the input norms. On the diagonal this defines the polynomial
extension of $\Phi$.

Write $E=E_b$, $V=2\delta_{1/2}-\delta_0-\delta_1$, and
$L(x)=\Phi(E+x)-E$ for $x$ of total mass zero. This subspace is invariant.
The pivotal identity extends to all such signed directions by taking
differences of probabilities and then using complex linearity. Thus the
linear part of $L$ is $\lambda I$. Expanding the product and telescoping
each term of degree at least two gives, for $\norm{x},\norm{y}\le r\le1$,
\begin{equation}\label{eq:local}
 \norm{L(x)-\lambda x}\le C_*\norm{x}^2,\qquad
 \norm{L(x)-L(y)}\le(\lambda+C_*r)\norm{x-y}.
\end{equation}
For instance $C_*=\sum_{j=2}^n j\binom nj$ works for both estimates.

\subsection{Convergence at the expanding scale}
For complex $s$, use the polynomial $P_k(s)=E+L^k(s\lambda^{-k}V)$,
where superscripts denote iteration. For $|s|\le\epsilon$ and $0\le j\le k$,
\[
 x_j=L^j(s\lambda^{-k}V),\qquad
 \norm{x_j}\le 2\norm V |s|\lambda^{j-k}.
\]
Indeed, choose $2\norm V\epsilon<1$. Assuming the bounds before step $j$,
the factor beyond linear growth is at most
\[
 \prod_{i<j}(1+C_*\norm{x_i}/\lambda)
 \le \exp\!\left(\frac{2C_*\norm V\epsilon}{\lambda(\lambda-1)}\right)
 \le 2
\]
by taking $\epsilon$ small enough. This proves the induction.

Compare the first iterate for $k+1$ with the initial point for $k$.
Their distance is $O(|s|^2\lambda^{-2k})$ by \eqref{eq:local}.
The product of the next $k$ Lipschitz factors is at most $2\lambda^k$
by the same calculation, since the two matched orbits satisfy identical
radius bounds. Thus $\norm{P_{k+1}(s)-P_k(s)}=O(|s|^2\lambda^{-k})$.
Summation gives convergence with error $O(|s|^2\lambda^{-k})$ on this disk.
On a disk of radius $R$, fix $j$ so that $R/\lambda^j\le\epsilon$ and use
\[
 P_{k+j}(s)=\Phi^j\big(P_k(s/\lambda^j)\big).
\]
For fixed $j$ the polynomial on the right is Lipschitz on bounded sets,
so the error on this disk is $O_R(\lambda^{-k})$. The limit $P$ is entire
by locally uniform convergence, or directly by the Cauchy integral formula.
At real $s\ge0$ it is a probability law by norm closure. At zero every
$P_k$ has value $E$ and derivative $V$. Passing to the limit in
$P_{k+1}(\lambda s)=\Phi(P_k(s))$ gives the scaling equation.

The linear term of $t(P(s))$ vanishes since $t(V)=0$. If its quadratic
coefficient is $c$, the scaling equation gives
$\lambda^2 c=\lambda c-A$. Indeed the linear part of $L$ multiplies the
second-order correction by $\lambda$, and the quadratic part on $V$
contributes $-A$ by Lemma~\ref{lem:or}. This proves the expansion in
Theorem~\ref{thm:main}.

\subsection{The slope and the cutoff}
The mean $m(s)$ is nonincreasing by Lemma~\ref{lem:upgrade} and passage to
the limit. For small positive $s$ it is strictly below $b$ and its derivative
is negative, by analyticity and the quadratic term. The inequality
$m(\lambda s)\le F(m(s))$ then implies decay to zero along each geometric
sequence $\lambda^j s$ and hence at infinity.

To show the derivative never vanishes on $(0,\infty)$, first observe that
$P(s)$ has positive atoms at both endpoints for every finite $s\ge0$.
This holds near zero by convergence in variation to $E$ as $s\to0$.
It propagates to $\lambda s$ because all children can simultaneously be
perfect, or all can simultaneously be uninformative.

Choose a coordinate $i$ and an endpoint pattern on the other sites making
$i$ pivotal. Such a pattern exists since $\sum\pi_i=\lambda>0$.
Let $p(s)>0$ be its probability with independent $P(s)$ inputs.
For $0<s<u$ and large $k$, replace the inputs of $\Phi$ one at a time
from $P_k(s)$ to $P_k(u)$, starting at $i$. Each replacement can only
decrease the mean by the channel order. For the first replacement this is
true even conditional on the other reliability labels, since the labels
are observed and independent of the encoded bits. On the specified pattern
the decrease is exactly $t(P_k(s))-t(P_k(u))$. The pattern probabilities
converge by total variation. Consequently
\[
 m(\lambda s)-m(\lambda u)\ge p(s)\big(m(s)-m(u)\big).
\]
Letting $u\downarrow s$ gives $-\lambda m'(\lambda s)\ge p(s)(-m'(s))$.
The strict sign near zero propagates to all positive arguments, completing
the proof of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Corollary~\ref{cor:cutoff}]
Starting at mean $b$, the mean cannot increase along any orbit, by the
erasure bound. Thus crossing by depth $k$ is equivalent to having mean at
most $a$ at that depth. The worst mean is a continuous nonincreasing
function of $h$ and equals $b$ at zero. For fixed $s$ on either side of
$s_a$, the limiting means straddle $a$. This gives existence for large $k$
and $\lambda^k h_k(a)\to s_a$. On a small closed interval about $s_a$,
$-m'$ is bounded below by a positive constant. Applying the mean value
theorem to the uniform approximation on this interval gives
$|\lambda^k h_k(a)-s_a|=O_a(\lambda^{-k})$. Comparing $h$ with successive
cutoffs yields the depth formula. Every $h>0$ eventually exceeds the cutoff
for each $a>0$ below $b$, proving the last assertion.
\end{proof}

\subsection{The tail}
A singleton determining set would imply $F(t)\ge t$, so $d\ge2$.
Every determining set contains the support of a vector $w\in C^\perp$
with $w\cdot v=1$. Indeed a linear functional separating the projected
shift from the projected subspace extends by zero to such a $w$.
Conversely $w\cdot X=U$. Taking the parity of the reported bits on a
minimum support has correlation $t(\mu)^d$ with the input sign by independence
of the noise. Optimal decoding does at least as well. A union bound on
determining supports and Lemma~\ref{lem:upgrade} give the other inequality in
\[
 t(\mu)^d\le t(\Phi\mu)\le 2^n t(\mu)^d.
\]
Thus $g(s)=-\log m(s)$ satisfies $-n\log 2\le g(\lambda s)-dg(s)\le0$.
The sequence $d^{-j}g(\lambda^js)$ converges uniformly for $s>0$ by a
geometric bound on its increments. The continuous limit $D$ satisfies
$D(\lambda s)=dD(s)$ and $0\le g(s)-D(s)\le n\log 2/(d-1)$.
Since $g(s)\to\infty$, $D$ is positive first for large $s$ and then everywhere
on $(0,\infty)$ by scaling. We obtain
\[
 -\log m(s)=s^{\log d/\log\lambda} B(\log_\lambda s)+O(1),\qquad
 B(x)=d^{-x}D(\lambda^x).
\]
The amplitude $B$ is positive, continuous and $1$-periodic. Whether it varies
with $x$ is a separate question.

\section{Dual codes and the Steane example}
\subsection{A distance criterion}
Write $C_0=C$, $C_1=C+\langle v\rangle$ and
\[
 d_X=\min_{z\in C_1\setminus C_0}|z|,\qquad
 d_Z=\min_{w\in C_0^\perp\setminus C_1^\perp}|w|,
\]
where bars denote Hamming weight. The parity characterization gives $d=d_Z$.
On the other hand, the projections onto $S$ coincide precisely when $v+C$
contains a vector vanishing on $S$. Thus the complement of a failing set
contains a support from $C_1\setminus C_0$.

\begin{corollary}\label{cor:dual}
If $d_X,d_Z\ge2$, then $F$ has a unique interior fixed point $b$ and
$F'(b)>1$. The reversed dual pair $C_1^\perp\subset C_0^\perp$ has fixed
point $1-b$ with the same derivative. In particular the two component
channels of a binary CSS code encoding one qubit with distance at least two
have the same coefficient of $\log(1/h)$ in Corollary~\ref{cor:cutoff}.
\end{corollary}

\begin{proof}
The scalar crossing is classical in coherent-system reliability
\cite[Section~1]{brown}. We give the argument to include the strict derivative.
The support characterizations give $F(t)=O(t^{d_Z})$ near zero and
$1-F(t)=O((1-t)^{d_X})$ near one. Hence $F(t)-t$ changes sign.

Expand $f$ in the orthonormal products of $(x_i-t)/\sqrt{t(1-t)}$ for
independent Bernoulli variables $x_i$ of mean $t\in(0,1)$. The variance
sums squared coefficients over nonempty index sets. Summing the expected
conditional variances at single sites weights each squared coefficient by
the size of its index set. Since the Boolean increments are zero or one,
this latter sum equals $t(1-t)F'(t)$. The inequality is strict. Indeed
a nonconstant increasing affine Boolean function is a single coordinate,
as two positive increments would give range at least two. Both distance
bounds exclude this case. Thus
\[
 F(t)(1-F(t))<t(1-t)F'(t).
\]
It follows that $\log(F/(1-F))-\log(t/(1-t))$ is strictly increasing.
Its zero is unique, and the strict inequality there gives the slope.
Finally the complement characterization gives
$F_{\rm dual}(t)=1-F(1-t)$, proving the remaining assertions.
\end{proof}

\subsection{Seven coordinates}
For the Steane code \cite{steane}, take $C$ to be the row space of the
matrix with columns the seven nonzero vectors of $\mathbb F_2^3$, and take
$v$ to be the all-ones word. Nonzero words of $C$ have weight four and
their supports intersect pairwise in two sites when distinct. Hence
$C^\perp=C+\langle v\rangle$. The minimal determining supports are the
seven triples $\{i,j,i+j\}$, the lines of the Fano plane.

The erasure threshold and recovery counts are known
\cite{lee,song,pei}. For clarity, two lines meet in one point, so no
four-set contains two lines. Every five-set contains a line since at most
five lines meet the two omitted points. Counting successful sets gives
\[
 F(t)=7t^3(1-t)^4+28t^4(1-t)^3+21t^5(1-t)^2+7t^6(1-t)+t^7.
\]
Thus $b=1/2$ and $\lambda=63/32$.

For the curvature, fix omitted sites $i,j$. The other five sites are $i+j$
and the four points $Q$ outside the span of $i,j$. A pair in those five
with sum $i$ must lie in $Q$, and likewise for sum $j$. These pairs form
two disjoint perfect matchings on $Q$. An OR event needs an edge from each
matching and hence at least three points of $Q$. Any three suffice. No
triple inside $Q$ is a line, but including $i+j$ with three such points
would complete a line by the third matching. Thus exactly the four triples
of $Q$ and $Q$ itself give the OR event. Each pair contributes $5/32$, so
$A=105/32$. In particular the mean profile starts as
\[
 m(s)=\tfrac12-\frac{105/32}{(63/32)^2-63/32}s^2+O(s^3).
\]
The distributional window describes channels with this fixed input mean.
It makes no assertion about equality of the operational bit-flip thresholds
studied in \cite{pei}.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{ahlberg} D.~Ahlberg and J.~E.~Steif, with an appendix by G.~Pete,
Scaling limits for the threshold window: When does a monotone Boolean
function flip its outcome? \DOI{10.1214/16-AIHP786}.
\bibitem{brown} J.~I.~Brown and L.~Mol, The shape of node reliability.
\arxiv{1703.10573}.
\bibitem{costin} O.~Costin and G.~Giacomin, Oscillatory critical amplitudes
in hierarchical models and the tail of the Harris random variable.
\arxiv{1206.1468}.
\bibitem{geiger} B.~C.~Geiger, The fractality of polar and Reed--Muller codes.
\arxiv{1506.05231}.
\bibitem{korada} S.~B.~Korada, E.~\c{S}a\c{s}o\u{g}lu and R.~Urbanke,
Polar codes: Characterization of exponent, bounds, and constructions.
\arxiv{0901.0536}.
\bibitem{lee} D.~Lee and B.~Yoshida, Randomly monitored quantum codes.
\arxiv{2402.00145}.
\bibitem{pei} Y.~R.~Pei, Certified bit-flip thresholds for the concatenated
Steane code, version 2 (2026). \DOI{10.5281/zenodo.25041834}.
\bibitem{poulin} D.~Poulin, Optimal and efficient decoding of concatenated
quantum block codes. \arxiv{quant-ph/0606126}.
\bibitem{rahn} B.~Rahn, A.~C.~Doherty and H.~Mabuchi,
Exact performance of concatenated quantum codes. \arxiv{quant-ph/0206061}.
\bibitem{song} X.~Song and R.~Cao, Arithmetic of qudit dimensions governs
erasure correction on the Fano plane and stabilizer-state entanglement.
\arxiv{2610.18905v2}.
\bibitem{steane} A.~Steane, Multiple-particle interference and quantum error correction.
\arxiv{quant-ph/9601029}.
\bibitem{tal} I.~Tal and A.~Vardy, How to construct polar codes.
\arxiv{1105.6164}.
\end{thebibliography}
\end{document}